\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=30mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\definecolor{ink}{RGB}{24,62,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The complexity of two-variable logic with one partial order},
 pdfauthor={Mingzheng Lu}]{hyperref}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=*}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\po}{\ensuremath{\mathrm{FO}^{2}[{<}_{\mathrm{po}}]}}
\newcommand{\dexp}{\textsc{2-ExpTime}}
\newcommand{\expt}{\textsc{ExpTime}}
\newcommand{\inc}{\mathrel{\perp}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\ic}{\mathord{\parallel}}
\newcommand{\uu}{\mathcal U}
\newcommand{\vbelow}{\mathcal V}
\newcommand{\hup}{\widehat{\mathcal U}}
\newcommand{\hdown}{\widehat{\mathcal V}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Orbs}{\mathcal O}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{\bfseries The complexity of two-variable logic\\ with one partial order}
\author{Mingzheng Lu\\[3pt]\small School of Philosophy, Beijing Normal University}
\date{16 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that general satisfiability for two-variable first-order logic with equality and one distinguished strict partial order is \dexp-complete. The same bound holds when all other relation symbols are unary. For a normal form that lists the unary types, admissible pair relations and witness requirements explicitly, we give a deterministic exponential-time algorithm. The main difficulty is that every element of one type may have to be comparable with every element of another, while the direction of comparison varies from pair to pair. We decompose each type into connected components of incomparability and compress all but its endpoint components. This confines the remaining choices of direction to a finite family of chains. Pairs of cuts on these chains describe the other elements. A greatest fixed point on finitely many orbits eliminates these elements, leaving a tree automaton problem with subtree extrema. A Lean~4 formalization establishes decidability and the lower bound. Formal verification of the time upper bounds is in progress.
\end{abstract}

\section{Introduction}

Consider two unary predicates \(A,B\) on a partially ordered set. The sentence
\begin{equation}\label{eq:ent}
 \forall x\forall y\,\bigl((A(x)\land B(y))\to(x<y\lor y<x)\bigr)
\end{equation}
requires all cross pairs to be comparable. For a fixed \(a\in A\), the elements of \(B\) may lie on either side of \(a\). Where the division falls matters even for witnesses of a third type. If \(c\) must be incomparable with \(a\) and above some \(b\in B\), then every such witness \(b\) must lie below \(a\). The same element \(c\) can have obligations involving several other types. The decision problem thus involves choosing directions for whole families of pairs while preserving witnesses for individual elements.

We write \(\po\) for two-variable first-order logic with equality over finite relational signatures with one distinguished strict partial order \(<\). Ordinary relations may have arbitrary arity. Variables may be rebound. Domains are nonempty, and general satisfiability allows finite and infinite structures. For example, \(\forall x\exists y\,x<y\) has a model on the integers and forces every model to be infinite. We call the restriction to unary ordinary predicates the \emph{monadic case}.

\begin{theorem}\label{thm:main}
General satisfiability for \(\po\) is \dexp-complete under polynomial-time many-one reductions. It remains \dexp-complete in the monadic case.
\end{theorem}

The intermediate problem uses a finite list of colours for the unary types. Its constraints specify the allowed relations between colours and, for each colour, the sets in which witnesses above, below or incomparable with a given point must be found. Section~\ref{sec:normal} gives the precise syntax.
\begin{theorem}\label{thm:explicit}
General satisfiability of the explicit coloured normal form is in \expt.
\end{theorem}

\paragraph{Background.}
Pratt-Hartmann \cite{PH} proved decidability of finite satisfiability for two-variable logic with one transitive relation and for the special case of one partial order. For general satisfiability, Szwast and Tendera \cite{ST} treated the fragment with transitive witnesses. Marzec and Tendera \cite{MT} studied incomparable witnesses and established decidability for a fragment admitting both kinds of witnesses under restrictions on the universal part. Their analysis isolates the role of \emph{entanglement}, the constraint in~\eqref{eq:ent} on distinct types. We allow arbitrary patterns of entanglement together with all three kinds of witness.

The general satisfiability problem with one transitive relation also becomes decidable by Theorem~\ref{thm:main} and Pratt-Hartmann's reduction \cite[Lemma~36 in the preprint]{PH}. Indeed, the reduction represents the cliques of the transitive relation by points of a strict partial order. For a sentence having a model with at least two cliques, the translated sentence has a partial order model. Conversely, any model of the translation yields a model of the original sentence. In a single clique of size at least two the transitive relation is universal, so one can replace its atoms by truth and require two distinct points. The resulting sentence can be tested by Theorem~\ref{thm:main} with an unused order symbol. Singleton structures can be checked directly. The reduction can increase the input length exponentially, so the complexity analysis below uses the strict partial order signature throughout.

The complexity lower bound has its origin in Kiero\'nski's work on transitive guards \cite{K03,K06}. Kiero\'nski and Tendera \cite[Remark~6.12]{KT} already observed that the construction gives hardness for partial orders. Section~\ref{sec:hard} gives a direct translation of the equality-free guarded source problem that works for arbitrary transitive models.

\paragraph{Proof strategy.}
The first reduction keeps the explicit instance singly exponential in the sentence length. The next step is structural. Within one colour, the connected components of incomparability are linearly ordered. Shifting a request to a later component and then shifting its witness again makes the comparison uniform across both components. The construction leaves at most two components of each colour uncompressed. Between compressed representatives the remaining choices in~\eqref{eq:ent} concern chains.

We keep the elements on these chains, called \emph{protected} points, and describe every other point by its position relative to each chain. Two cuts delimit the interval of incomparable points. Section~\ref{sec:reconstruction} gives a transitive relation on copies of these descriptions. The essential feature is that a pair can be used for a comparison at different integer levels while copies at the same level can supply incomparable witnesses. Sections~\ref{sec:parameters} and~\ref{sec:orbit} reduce all interactions with the chains to a polynomial number of parameters.

Finally, we place the protected points in the inorder of a binary tree. We use the subtree extrema method of Toru\'nczyk and Zeume \cite{TZ}. We give the construction and its size analysis for the particular queries needed here. Only polynomially many numerical registers are needed, although the fixed point can contain exponentially many orbits.

\section{From sentences to coloured orders}\label{sec:normal}

Write \(x\inc y\) if \(x\ne y\), \(x\not<y\) and \(y\not<x\). The three possible relations of a point \(x\) to a distinct point \(y\) are denoted by
\[
 \rho_{\up}(x,y)\ \equiv\ x<y,\qquad
 \rho_{\dn}(x,y)\ \equiv\ y<x,\qquad
 \rho_{\ic}(x,y)\ \equiv\ x\inc y .
\]
A coloured order has a map \(t\) from its domain to a finite set \(\Sigma\). For \(A\subseteq\Sigma\) write \(A(x)\) for \(t(x)\in A\), using \(\alpha(x)\) for a single colour. We use the following presentation of the basic conditions of \cite{MT}, with an explicit list of possible target colours in each request. In the two-colour rows \(\alpha\ne\beta\).

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Meaning\\
\midrule
B1 & At most one point has colour \(\alpha\).\\
B2a, B2b & Distinct \(\alpha\)-points, respectively all \(\alpha,\beta\) pairs, are incomparable.\\
B3 & Every \(\alpha\)-point is below every \(\beta\)-point, written \(\alpha\ll\beta\).\\
B4 & For an \(\alpha\)-point \(x\) and a \(\beta\)-point \(y\), either \(x<y\) or \(x\inc y\).\\
B5a & The \(\alpha\)-points form a chain.\\
B5b & Every \(\alpha\)-point is comparable with every \(\beta\)-point.\\
B6, B7, B8 & \(\forall x\,(\alpha(x)\to\exists y\,(A(y)\land\rho_\delta(x,y)))\) for \(\delta=\up,\dn,\ic\), respectively.\\
B9, B10 & \(\forall x\,A(x)\), respectively \(\exists x\,A(x)\).\\
\bottomrule
\end{tabular}
\end{center}

An \emph{explicit instance} lists its colours and a conjunction of these conditions. Write \(\Ob(\alpha)\) for its requests \(e=(\alpha,\delta,A)\). The sets \(A\) may overlap and may contain the source colour. All lists, including argument lists of atoms in the original syntax, are explicit. We measure length in bits, with binary indices and at least one bit per listed colour. Equivalently the number of colours can be given in unary. In particular, a list of targets is charged for every entry.

Intersecting B1--B5 gives a table \(D_{\alpha\beta}\subseteq\{\up,\dn,\ic\}\) of allowed relations for distinct points. Reversing the indices interchanges the arrows. Conversely, for different colours a two-element table is B5b or an orientation of B4. A singleton gives B2b or an orientation of B3. For identical colours the table is invariant under reversal, so it is empty, \(\{\ic\}\), \(\{\up,\dn\}\) or full. These cases give B1, B2a, B5a or no restriction. We branch on the nonempty set of colours that occur, check B9 and B10, restrict targets and reject the branch if a cross table between present colours is empty or if a request at a present colour has no remaining target. All retained colours are required to occur. In particular, we use B5b only for the table \(\{\up,\dn\}\).

We use \emph{substitution} in a strict partial order repeatedly. Replace each point by a nonempty disjoint ordered set, keep its internal order, and order different sets uniformly by the original order. This gives a strict partial order. A path of length two either stays inside one set or projects, after removing repetitions, to a strict comparison of its endpoints. Every witness outside a set works for all its points of the same colour.

\subsection{Eliminating ordinary relations}

We use the three witness classes and disjoint target sets of Pratt-Hartmann's spread normal form \cite[Section~4 of the preprint]{PH}. To control the length of the explicit lists, we store a singleton index only when a request refers to that singleton. Requests going in the opposite direction will be distributed among copies.

\begin{proposition}\label{prop:scott}
For a sentence of length \(n\) one can deterministically enumerate at most \(2^{2^{n^{O(1)}}}\) explicit instances. Each takes \(2^{n^{O(1)}}\) time to construct from its branch data. The sentence is satisfiable exactly when some instance is satisfiable.
\end{proposition}

\begin{proof}
First use the Scott normal form construction. Name quantified subformulas from the inside out. Each has at most one free variable. For instance, to define \(P(x)\) by \(\exists y\,\theta(x,y)\) include
\[
 \forall x\exists y\,(\neg P(x)\lor\theta(x,y)),\qquad
 \forall x\forall y\,(P(x)\lor\neg\theta(x,y)).
\]
Guess truth values of closed subformulas and verify them by the corresponding unary existential or universal conditions, checking the outer Boolean combination. Fix nullary predicates in the same way. Using one definition per occurrence yields polynomial size on each branch. Apart from the unary conditions we have
\begin{equation}\label{eq:scott}
 \forall x\forall y\,\chi(x,y)\ \land\
 \bigwedge_{j=1}^{d}\forall x\exists y\,\psi_j(x,y)
\end{equation}
with quantifier-free matrices.

An old type specifies unary predicates and diagonal values of all relevant ordinary relations. Discard types violating \(\chi(x,x)\) or a unary universal condition. On a pair of different elements \(u,v\), a \emph{record} gives the values of ordinary atoms using both elements. Include the argument patterns occurring in the input and their reversals, identifying identical tuples of the same symbol. Thus the record has polynomially many bits even when arities vary. For given types and direction it is legal if it satisfies both \(\chi(u,v)\) and \(\chi(v,u)\). Additional requests on this pair will be checked in the same record.

\paragraph{Branch data.}
Classify each old type as absent, singleton or ordinary. For each singleton use a unique colour with B1 and B10 and denote its point by \(r\). Fix directions and legal records between singletons. For every \(r,j\) choose \(r\) itself, another specified singleton, or an ordinary point as witness. In each off-diagonal case choose the direction. Check the first two alternatives immediately.

An ordinary colour contains an old type, a phase \(h\in\ZZ/3\ZZ\), a slot \(k\in\{0,\ldots,d\}\), and a choice for each \(j\) among self, a specified singleton, and a different ordinary point. Include the direction for each off-diagonal choice. Check self choices on the diagonal. A colour may also carry one mark \((r,j)\) for a singleton request assigned to an ordinary point. Require by B10 that every such mark occur. Transfer unary requirements by projection to old types and require each declared present type to occur.

\paragraph{Pair tables and requests.}
On a singleton pair impose its chosen direction. Between an ordinary point \(u\) and a singleton \(r\), admit a direction exactly when it agrees with all relevant choices and one legal record satisfies every \(\psi_j(u,r)\) assigned to \(r\), as well as \(\psi_i(r,u)\) if \(u\) bears the mark \((r,i)\). Only this last condition depends on the mark. Thus all requirements involving this particular pair are tested jointly.

Between ordinary points admit every direction with a legal record. For an ordinary source with an ordinary off-diagonal choice \(j\) in direction \(\delta\), introduce a request in direction \(\delta\). Its target list consists of those ordinary colours for which
\begin{equation}\label{eq:phase}
 h_{\rm target}=h_{\rm source}+1\pmod 3,\qquad k_{\rm target}=j
\end{equation}
and some legal record for these types in direction \(\delta\) also satisfies \(\psi_j(u,v)\).

\paragraph{From a model to a branch.}
Choose actual witnesses for~\eqref{eq:scott} and use the actual multiplicities. Each ordinary type occurs at least twice. Thus some off-diagonal relation is legal within that type. Use a finite antichain as a fibre if incomparability is legal, and a finite chain otherwise, since reversing a comparable pair supplies the reverse record. Replace each ordinary point by such a fibre with an unmarked copy for every phase and slot and one extra marked copy for each singleton request that selected this point. Keep singleton points unchanged.

Each copy inherits the outgoing choices of the original point. It supplies its own diagonal witnesses. The original singleton records verify all joint tests. For an ordinary off-diagonal witness use a copy of the chosen target satisfying~\eqref{eq:phase}. Substitution preserves its direction. Within a fibre only the universal table is needed.

\paragraph{From a branch to a model.}
Select a witness for every ordinary off-diagonal request. An unordered pair of ordinary points supports at most one selected request. Opposite requests would give \(2=0\) modulo \(3\), and two different requests from the same source would give two different slots to the target. Choose a legal record satisfying the selected request if present, or an arbitrary legal record otherwise. For pairs involving singletons use their joint tests. The marks supply witnesses for requests from singletons. Distinct unordered pairs concern disjoint off-diagonal tuples. Fill in the diagonal values, set all unused tuples arbitrarily, and forget the extra colours. This realizes~\eqref{eq:scott} and the defining conditions.

\paragraph{Size.}
There are at most \(2^{n^{O(1)}}\) old types. The singleton table and its assignments take singly exponentially many bits. Each ordinary colour contains polynomially many bits since every singleton index is polynomial in length and just one incoming mark is stored. Enumerating colours, pairs, requests and records takes singly exponential time per branch. Enumerating all branch strings gives the stated bound.
\end{proof}

\section{Compressing components of incomparability}\label{sec:blocks}

This section builds on factorizations of typed partial orders in \cite{PH,MT}. In the finite setting, the thinning argument in \cite[Lemma~8 of the preprint]{PH} moves upward requests to maximal elements of the relevant types. Here a type may have no maximal elements. We use the order of its incomparability components and shift only as far as a later component. This is enough to make the required comparisons uniform.

For each colour \(\alpha\), join two \(\alpha\)-points by an undirected edge when they are incomparable. The connected components, with connectivity by finite paths, are the \(\alpha\)-\emph{blocks}.

\begin{lemma}\label{lem:uniform}
The blocks of any one colour are linearly ordered, with every comparison between two different blocks in the same direction. The same uniformity holds between a block of each of two entangled colours.
\end{lemma}
\begin{proof}
Points in different blocks of the same colour are comparable by definition. For entangled colours comparability follows from B5b. If \(u\inc u'\) and both are comparable with \(v\), then \(u<v\) forces \(u'<v\), since \(v<u'\) would give \(u<u'\). Propagating along a path first in one block and then in the other proves uniformity. Transitivity on the blocks of one colour follows by choosing a point of the middle block.
\end{proof}

Mark the least and greatest block of each colour whenever they exist, marking a common endpoint only once. Call all other blocks \emph{ordinary}. Each ordinary block has an earlier and a later block of its colour. For \(x\) in an ordinary block let \(B(x)\) be this block, and for \(x\) in a marked block put \(B(x)=\{x\}\). Define
\begin{equation}\label{eq:prune}
 xEy\quad\Longleftrightarrow\quad
 x<y\ \land\
 \bigl(t(x)=t(y)\ \lor\
       \forall u\in B(x)\ \forall v\in B(y)\ u<v\bigr).
\end{equation}
Let \(<'\) be the positive transitive closure of \(E\).

\begin{lemma}[Shifting witnesses]\label{lem:prune}
Replacing \(<\) by \(<'\) preserves the instance. Every ordinary block has a uniform relation to each outside point. Each upward or downward request from an ordinary block has a common witness outside it.
\end{lemma}
\begin{proof}
We have \(E\subseteq {<'}\subseteq {<}\), so the new relation is a strict partial order and preserves every old incomparability. All same-colour comparisons, all B3 pairs and, by Lemma~\ref{lem:uniform}, all entangled comparisons belong to \(E\). Thus all universal conditions and all incomparable requests hold.

Consider an upward request \((\alpha,\up,A)\) at \(x\). If its block is ordinary choose \(x'\) in a later \(\alpha\)-block, and otherwise put \(x'=x\). Take an old witness \(y'\) for the same request at \(x'\). If \(y'\) is in an ordinary block take \(y\) in a later block of its colour, and otherwise put \(y=y'\). For every \(u\in B(x)\) and \(v\in B(y)\),
\[
                    u\le x'<y'\le v .
\]
Consequently \(uEy\) for all \(u\in B(x)\). In particular \(y\) lies outside \(B(x)\) and its colour belongs to \(A\). Applying the argument to the reverse order handles downward requests.

Suppose \(u\) belongs to an ordinary block \(C\), \(v\notin C\) and \(u<'v\). On an \(E\)-path from \(u\) to \(v\) take the first edge leaving \(C\), say \(zEw\). If \(w\) has the same colour, Lemma~\ref{lem:uniform} gives \(u'Ew\) for every \(u'\in C\). For different colours this follows from~\eqref{eq:prune}. Append the remaining path. For \(v<'u\) use the last edge entering \(C\). Uniformity of both directions gives uniformity of incomparability as well.
\end{proof}

\begin{proposition}[Reduction to chains]\label{prop:compress}
From an explicit instance of length \(m\) we can enumerate \(2^{m^{O(1)}}\) branches, each a polynomial-size instance in which both endpoints of every B5b condition are chain colours. The original instance is satisfiable exactly when some branch is satisfiable.
\end{proposition}
\begin{proof}
In the pruned order collapse each ordinary block to a representative and keep every point of marked blocks. By Lemma~\ref{lem:prune} comparisons between distinct quotient points are well defined. To compose two such comparisons use the same original point in the middle class. This proves transitivity, and the uniform directions exclude cycles.

Each representative records a template for expansion, either a singleton or a two-point antichain. Use the latter for a block with at least two points. Such a block contains an incomparable pair by connectedness. Every point of the block has an incomparable neighbour, since a path to another point starts with one. By Lemma~\ref{lem:prune} all comparison requests have outside witnesses. An incomparable request with no outside witness must include the source colour among its targets and is covered by the antichain.

Here are the finite choices that describe this quotient without access to the model.
\begin{enumerate}
\item For each colour choose the endpoint pattern (neither, least only, greatest only, two distinct endpoints, or a single block). Give each marked block a separate nonempty colour. Only that colour is available in the single-block case, which is required for B1.
\item A representative colour records the old colour \(\alpha\), the template and the set \(I_C\) of marked blocks below the representative \(C\) among the marked blocks of colours entangled with \(\alpha\). Denote this latter collection by \(\mathcal D_\alpha\). Guess a nested list of at most \(|\mathcal D_\alpha|+1\) such subsets for each \(\alpha\), and use only entries in this list. Indeed \(C<C'\) gives \(I_C\subseteq I_{C'}\) and each strict increase adds a member.
\item Project every colour to its old colour and inherit its table on distinct quotient points. Check any internal template pair against the old table. Require all representatives of the same old colour to be mutually comparable. Order the marked endpoints of each colour with respect to each other and to its representatives as indicated by the pattern.
\item For old entanglements keep B5b between representatives, guess a uniform direction between two marked colours, and use \(I_C\) to orient every representative against each relevant marked colour. Uniformity in the extracted model follows from Lemma~\ref{lem:uniform}.
\item Pull back each target set along the projection. At a representative omit precisely those requests supplied to every point internally by its template. These are the incomparable requests accepting its own old colour when the template is an antichain. Transfer unary constraints by projection. Select the occurring refined colours and simplify the tables as in Section~\ref{sec:normal}.
\end{enumerate}

The pruned quotient realizes the corresponding choices. Conversely expand each representative by its template using substitution and keep the marked points. Any outside witness works over the whole template, and the omitted requests hold inside. The inherited tables give the original universal conditions after forgetting the extra colours.

For \(b=|\Sigma|\) there are at most \(2b\) marked colours and \(2b(2b+1)\) representative colours. All choices and resulting tables take polynomial space in \(m\) to list and can be written in polynomial time from the choices. All remaining entanglements have representative colours at both ends, and each such colour forms a chain.
\end{proof}

\section{Chains and cuts}\label{sec:chains}

Fix one resulting instance, of length \(q\), with colour set \(\Gamma\), \(g=|\Gamma|\). A colour subject to B5a or B1 is \emph{protected}. Its points form one of the distinguished chains \(S_1,\ldots,S_k\). All remaining colours and their points are \emph{free}. In particular, every entanglement now lies between protected chains. We allow \(k=0\).

\begin{lemma}\label{lem:dense}
Every satisfiable branch has a countable model in which each protected chain is a singleton or isomorphic to \((\QQ,<)\).
\end{lemma}
\begin{proof}
Start with a point of every colour. In successive rounds add one witness for every request at every point so far included. Take the induced order on the union. This is a countable model since the universal conditions are inherited. For each protected colour occurring at least twice replace every point of that colour by a copy of \(\QQ\). Its table admits both comparison directions. All witnesses can be taken in the fibres of the old witnesses since they were distinct from their sources. Each resulting nonsingleton chain is countable, dense and without endpoints. Indeed, between points of distinct fibres one may move upwards within the lower fibre. Cantor's characterization of the rationals applies.
\end{proof}

For a chain \(S_i\), write \(D_i\) for its linearly ordered set of all initial segments, including \(\varnothing,S_i\), ordered by inclusion. Suprema are unions and infima are intersections. For \(s\in S_i\) put
\[
 s^-=\{t\in S_i:t<s\},\qquad s^+=s^-\cup\{s\}.
\]
These are adjacent in \(D_i\). Conversely if \(C<D\) are adjacent, then \(D\setminus C\) is a singleton, since the closed initial segment of the smaller of two distinct points of the difference would be strictly intermediate.

In a model the position of \(x\) on axis \(i\) is given by the cuts
\begin{equation}\label{eq:cuts}
 L_i(x)=\{s\in S_i:s<x\},\qquad
 U_i(x)=\{s\in S_i:\neg(x<s)\}.
\end{equation}
Transitivity gives initiality and \(L_i(x)\le U_i(x)\). On its own axis \(s\) has coordinates \((s^-,s^+)\). For every \(s\in S_i\),
\begin{equation}\label{eq:end}
 s<x\ \Longleftrightarrow\ s^+\le L_i(x),\qquad
 x<s\ \Longleftrightarrow\ U_i(x)\le s^- .
\end{equation}
For \(x\notin S_i\) the points incomparable with \(x\) on this chain are exactly \(U_i(x)\setminus L_i(x)\).

\begin{example}\label{ex:layers}
Let \(S=\{s_r:r\in\QQ\}\) be ordered by its indices. At each \(r\) add a point \(f_r\) of a second colour. Order points of different indices by index and keep \(s_r,f_r\) incomparable. At \(f_0\) the two cuts on \(S\) are \(s_0^-\) and \(s_0^+\). The only possible incomparable witness on \(S\) is \(s_0\). The two cuts have the same numerical boundary and differ in one membership decision. This distinction will enter both the orbit calculation and the tree encoding.
\end{example}

Choose a linear extension of the countable model and embed it in \((0,1)\), writing \(a(x)\) for its coordinate. One may order the incomparable pairs successively, closing under transitivity at each step, and then insert the elements of the resulting countable linear order one at a time into the rationals. Let \(\uu_x,\vbelow_x\) be the sets of colours occurring strictly above and strictly below \(x\), respectively. A \emph{label} and a \emph{profile} have the form
\[
 \sigma_x=(t_x,\uu_x,\vbelow_x),\qquad
 v_x=\bigl(\sigma_x,a(x),(L_i(x),U_i(x))_{1\le i\le k}\bigr).
\]
Along a protected chain \(\uu_x\) decreases by inclusion and \(\vbelow_x\) increases. As the colour is constant, at most \(2g+1\) labels occur on the chain. We guess this list of occurring labels for each chain, together with its shape as in Lemma~\ref{lem:dense}. B1 forces the singleton shape.

\section{Reconstructing the order}\label{sec:reconstruction}

We now start from abstract profiles. Give each protected point one profile, with its own cuts as specified above. Use distinct \(a\)-values on the protected points, increasing along each chain. A free profile has a free colour and may have any \(a\in(0,1)\). In every profile require \(L_i\le U_i\) and require
\[
 b\in\uu_x\ \Longrightarrow\ \up\in D_{t_x b},\qquad
 b\in\vbelow_x\ \Longrightarrow\ \dn\in D_{t_x b}.
\]
The sets in a label now serve as permissions for comparisons. The construction will use only the information about them specified in the following tests.

\subsection{Possible and forced comparisons}

Write \(\hup_x=\uu_x\cup\{t_x\}\) and \(\hdown_x=\vbelow_x\cup\{t_x\}\). Define
\begin{align}
 P(x,y)&\iff \hup_y\subseteq\uu_x\ \land\ \hdown_x\subseteq\vbelow_y,\nonumber\\
 M(x,y)&\iff \bigwedge_i\bigl(L_i(x)\le L_i(y)\land U_i(x)\le U_i(y)\bigr),\nonumber\\
 W(x,y)&\iff \bigwedge_i\bigl((x\in S_i\Rightarrow x^+\le L_i(y))\land
                   (y\in S_i\Rightarrow U_i(x)\le y^-)\bigr),\nonumber\\
 Q(x,y)&\iff P(x,y)\land M(x,y)\land W(x,y)\land a(x)<a(y).\label{eq:Q}
\end{align}
Membership in \(S_i\) here means that the point is protected on that chain. In an actual model \(x<y\) implies \(Q(x,y)\) by transitivity and~\eqref{eq:end}. For example, \(s\in U_i(x)\) rules out \(y<s\), since \(x<y<s\) would contradict membership.

B3 comparisons propagate through the two labels. Put
\begin{equation}\label{eq:F}
 F(x,y)\quad\Longleftrightarrow\quad
 \exists p\in\hup_x\ \exists r\in\hdown_y\ (p\ll r).
\end{equation}
With actual labels this yields \(x\le u<v\le y\) for points \(u,v\) of colours \(p,r\). We impose two global conditions on the profiles.
\begin{enumerate}[label=(G\arabic*),ref=G\arabic*]
\item\label{g:forced} Every pair satisfying \(F(x,y)\) satisfies \(Q(x,y)\).
\item\label{g:chain} For distinct points on one protected chain or on two entangled chains, \(a(x)<a(y)\) implies \(Q(x,y)\).
\end{enumerate}
These conditions hold for profiles extracted from a model. In particular, for \ref{g:chain}, comparability is given by the table and the direction follows from the linear extension.

\subsection{Four families of edges}

Retain each protected point once. For every selected free profile take copies indexed by \(\ZZ\times\{0,1\}\), writing \(z(x)\) for the integer index. All profile data are shared by the copies. In addition to \(F\) put
\begin{align*}
 G(x,y)&\iff Q(x,y)\ \land\ \text{at least one endpoint is protected},\\
 H(x,y)&\iff Q(x,y)\ \land\ \text{both endpoints are free}
                         \ \land\ \exists i\ (U_i(x)<L_i(y)),\\
 T(x,y)&\iff Q(x,y)\ \land\ \text{both endpoints are free}
                         \ \land\ z(x)<z(y).
\end{align*}
Define the order by
\begin{equation}\label{eq:R}
                         R=F\cup G\cup H\cup T .
\end{equation}

\begin{lemma}\label{lem:trans}
Under \ref{g:forced}, \(R\) is a strict partial order.
\end{lemma}
\begin{proof}
First \(Q\) is transitive. Compose the inclusions in \(P,M\) and the strict inequalities in \(a\). If \(x\in S_i\) and \(Q(x,y),Q(y,w)\), then \(x^+\le L_i(y)\le L_i(w)\). If \(w\in S_i\), then \(U_i(x)\le U_i(y)\le w^-\). This proves \(W(x,w)\).

Every \(R\)-edge satisfies \(Q\), hence strictly increases \(a\). Suppose \(xRyRw\), so \(Q(x,w)\). If the first edge is forced by \(p\ll r\), then \(r\in\hdown_y\subseteq\vbelow_w\) and \(F(x,w)\) holds. For a forced second edge use \(\hup_y\subseteq\uu_x\). If either outer point is protected we have \(G(x,w)\). For free outer points with \(y\in S_i\) the two endpoint tests give
\[
                   U_i(x)\le y^-<y^+\le L_i(w),
\]
hence \(H(x,w)\). For three free points any strict separation in \(H\) persists under composition by \(M\). In the remaining case both edges are in \(T\), so \(z(x)<z(y)<z(w)\). This gives \(T(x,w)\).
\end{proof}

\subsection{Tests for witnesses}\label{sec:tests}

For each request test the target colour first. An upward witness requires \(Q(x,y)\) and a downward one \(Q(y,x)\). Incomparable witnesses use the following tests.
\begin{enumerate}[label=(I\arabic*),ref=I\arabic*]
\item\label{ic:ff} For free \(x,y\) require \(\neg F(x,y)\), \(\neg F(y,x)\) and, for every \(i\),
\[
                    L_i(x)\le U_i(y),\qquad L_i(y)\le U_i(x).
\]
\item\label{ic:fp} For free \(u\) and \(s\in S_j\) in either order require
\[
                         L_j(u)\le s^-<s^+\le U_j(u).
\]
\item\label{ic:pp} For protected \(x\) and protected target \(y\in S_j\) require
\[
 (a(x)<a(y)\land y\in U_j(x))\ \lor\
 (a(y)<a(x)\land y\notin L_j(x)).
\]
\end{enumerate}

\begin{lemma}\label{lem:tests}
Actual witnesses pass the tests on profiles extracted from a model. Conversely, in~\eqref{eq:R}, each passing target supplies a witness for every copy of its source.
\end{lemma}
\begin{proof}
The necessity for comparisons follows from~\eqref{eq:Q}. For an incomparable pair \(F\) fails in both directions. If \(U_i(x)<L_i(y)\), any point of the difference gives \(x<s<y\), which proves the necessity of \ref{ic:ff} in both directions. The other two tests follow from~\eqref{eq:cuts}.

For sufficiency, a comparison with a protected endpoint belongs to \(G\). Between free points choose the target at level \(z(x)+1\) or \(z(x)-1\) as appropriate, using \(T\). For \ref{ic:ff} take the same level and use the other bit if the profiles coincide. This gives distinct points, excludes \(T\) in both directions, and the test excludes \(F,H\). For \ref{ic:fp} the two outer inequalities make \(W\) fail in opposite directions. For \ref{ic:pp}, the strict \(a\)-inequality excludes one direction and the membership test excludes \(W\) in the other by initiality. Thus neither direction satisfies \(Q\).
\end{proof}

\begin{proposition}\label{prop:reconstruct}
A branch is satisfiable if and only if there are protected chains of the chosen shapes (for some choice), protected profiles and a set of free profiles satisfying the label and occurrence conditions, \ref{g:forced}, \ref{g:chain}, and all witness tests.
\end{proposition}
\begin{proof}
Extraction uses Lemma~\ref{lem:dense} and the preceding observations. Conversely use~\eqref{eq:R}. Lemma~\ref{lem:trans} gives a strict partial order. Every edge respects the allowed directions by \(P\). B3 is included in \(F\), and the required chain and cross comparisons hold by \ref{g:chain} and \(G\). B1 follows from the shapes. Lemma~\ref{lem:tests} supplies all requests, and occurrence gives the unary conditions.
\end{proof}

\section{Finite parameters for the protected chains}\label{sec:parameters}

We choose parameters in two stages. At the finite stage we specify the order and equality of named coordinates on each axis, their cut kinds where applicable, and the bits described below. Later the tree will realize these data. The free part of the construction depends only on the finite description.

\subsection{Separating forced pairs}

For \(p\ll r\) put \(X_p=\{x:p\in\hup_x\}\) and \(Y_r=\{y:r\in\hdown_y\}\). Equation~\eqref{eq:F} expresses \(F\) as the union of at most \(g^2\) rectangles \(X_p\times Y_r\). For each rectangle guess that a specified side is empty and forbid membership in it, or impose the following separation conditions.

\begin{lemma}\label{lem:rect}
On a nonempty rectangle \(X_p\times Y_r\), the assertion that \(Q\) holds throughout is equivalent to the existence of the following parameters satisfying one-point tests on the two sides.
\begin{enumerate}
\item Choose two sets \(A,B\subseteq\Gamma\) so that the labels on the two sides satisfy
\[
\begin{array}{lll}
 x\in X_p\!: & A\subseteq\uu_x, &\hdown_x\subseteq B,\\
 y\in Y_r\!: & \hup_y\subseteq A, & B\subseteq\vbelow_y .
\end{array}
\]
\item For each coordinate \(C\in\{L_i,U_i:1\le i\le k\}\) take a cut \(d_C\) and require \(C(x)\le d_C\) on the left and \(d_C\le C(y)\) on the right.
\item On each axis \(i\) choose two further cuts \(e_i,f_i\) and impose
\[
\begin{array}{ll}
 x\in X_p\cap S_i\ \Rightarrow\ x^+\le e_i,&
 y\in Y_r\ \Rightarrow\ e_i\le L_i(y),\\
 x\in X_p\ \Rightarrow\ U_i(x)\le f_i,&
 y\in Y_r\cap S_i\ \Rightarrow\ f_i\le y^- .
\end{array}
\]
\item Choose \(d\in[0,1]\) and impose one separation convention throughout the rectangle, either
\[
                 a(x)<d\le a(y)
       \qquad\text{or}\qquad
                 a(x)\le d<a(y).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Composition gives \(P,M,W\) and strict increase of \(a\). Conversely take \(A\) to be the union of the \(\hup_y\) on the right and \(B\) the union of the \(\hdown_x\) on the left. For each weak separation take the union of the cuts on the left of that inequality, using the empty cut for an empty union. The corresponding conjunct of \(Q\) bounds this union on the right. Put \(d=\sup a[X_p]\). Every right value is at least \(d\). If some right value is \(d\), every left value is strictly less than \(d\). Otherwise every right value exceeds \(d\).
\end{proof}

This factorization allows us to add any collection of profiles passing the one-point tests while retaining \ref{g:forced} across the entire collection.

\subsection{Extrema for each protected label}

For every listed protected label \(\sigma\) let \(S_\sigma\) be the nonempty set of points bearing it. It lies on one chain. Name the supremum and infimum of each of \(a,L_i,U_i\) on \(S_\sigma\), recording for each extremum whether it is attained. Also name \(0,1\) and the empty and full cuts of each axis. For a nonempty set \(B\) on any of these complete axes, with \(u=\sup B\) and \(l=\inf B\), we use
\begin{equation}\label{eq:threshold}
\begin{aligned}
 (\exists b\in B\ b>c)&\iff u>c,\\
 (\exists b\in B\ b\ge c)&\iff u>c\lor(u=c\land u\in B),\\
 (\exists b\in B\ b<c)&\iff l<c,\\
 (\exists b\in B\ b\le c)&\iff l<c\lor(l=c\land l\in B).
\end{aligned}
\end{equation}
For instance, if \(u=c\), a weak lower bound \(b\ge c\) can be met exactly at a point attaining \(u\).

\begin{lemma}[Combining bounds]\label{lem:combine}
Let finitely many functions on a nonempty linear order be nondecreasing, each with values in a linear order. A finite family of strict or weak lower bounds on these functions has a common solution if each bound has a solution. The dual assertion holds for upper bounds.
\end{lemma}
\begin{proof}
Take the largest of one chosen solution for each lower bound. For upper bounds take the smallest. With an empty family any point works.
\end{proof}

For a free source \(x\) looking upwards, fix a protected target label \(\sigma\) on \(S_j\) whose colour is allowed. Test \(P\) on the two labels. The remaining conditions on \(y\in S_\sigma\) are
\begin{equation}\label{eq:freeup}
 a(y)>a(x),\quad L_i(y)\ge L_i(x),\quad U_i(y)\ge U_i(x)\ (1\le i\le k),
 \quad y^-\ge U_j(x).
\end{equation}
Here \(y^-=L_j(y)\). All target coordinates are nondecreasing by \ref{g:chain}, so~\eqref{eq:threshold} and Lemma~\ref{lem:combine} decide existence. For a downward request reverse the coordinate inequalities, test \(P(y,x)\) and use \(y^+\le L_j(x)\) as the endpoint condition. For incomparability, fixing the target colour already allows the entire chain \(S_j\). Test \(L_j(x)<U_j(x)\), which means some \(s\) lies in the difference, exactly as required by \ref{ic:fp}.

There are at most \(g^2\) rectangles and \(k(2g+1)\) protected labels. Each uses \(O(k+1)\) named coordinates and at most \(O(g+k+1)\) further bits for sets and flags. In particular the number of named coordinates is polynomial in \(q\).

\section{Eliminating the free points}\label{sec:orbit}

\subsection{Orbits of cuts}

On each \(D_i\) use the action induced by order automorphisms of \(S_i\) fixing each named cut as a set. The action on the real axis consists of increasing bijections of \([0,1]\) fixing its named values. Take these actions independently on different axes and keep all finite labels fixed. Both coordinates of a pair \((L_i,U_i)\) move under the same automorphism.

For \(S_i\cong\QQ\), besides the empty and full cuts, there are three kinds of cuts, namely \(s^-\) with a least element of the complement, \(s^+\) with a greatest element, and cuts with neither endpoint. Whenever one of \(s^-,s^+\) is named, name its mate as well. We call the two cuts \emph{paired}. This closure at most doubles the number of names. On a singleton axis both cuts are already named.

\begin{lemma}\label{lem:orbits}
The orbit of a finite tuple of cuts relative to the names is determined by the kinds, order, equalities and pairings of the entries and names. Realizability is decidable in polynomial time in this description. Each one-coordinate orbit is either a named singleton or has the two surrounding consecutive names as its unattained infimum and supremum.
\end{lemma}
\begin{proof}
The singleton case is immediate. On a dense axis identify \(S_i\) with \(\QQ\cap(0,1)\). Each rational position splits into the two consecutive cuts \(s^-,s^+\), while an irrational position gives just one cut. Complete the tuple by adding the missing mates, merge equal entries and check the endpoints, the kinds and the consecutive order of each pair. A missing mate of a lower cut must go immediately above it, and a missing mate of an upper cut immediately below it. Check agreement with all recorded pairings and names. Contract each pair to a rational position and mark each remaining interior position irrational. The resulting finite order can be filled in between fixed positions by density of both kinds of numbers. These operations take polynomial time.

For two realizations of the same data send corresponding rational positions to one another. Between consecutive specified positions the remaining rational points on either side form countable dense linear orders without endpoints. Choose an isomorphism on each of these intervals. Their union with the prescribed rational images maps all the cuts correctly and fixes the names. This proves the orbit description. Between consecutive names that leave room for a new cut, the available positions of each kind approach both boundaries. Closure under mates ensures that the left boundary there is never the lower half of a pair, nor the right boundary its upper half. The assertion on extrema follows.
\end{proof}

On the real axis only the order with respect to the names matters. Each orbit is a singleton or an open interval. A joint orbit of two free profiles adds at most four cuts on each chain and two real values. The projections must give the prescribed individual orbits. If a joint orbit has one realization, then for \emph{every} prescribed source in its source orbit there is a target realizing it. Indeed, apply a group element sending the first realization's source to the prescribed source, moving the target at the same time. This action is on the space of free profiles. For example, moving a cut on one axis need not preserve the labels on the chain. The tests involving a protected target depend only on the named extrema and the order of the source cuts relative to them.

\begin{lemma}\label{lem:lattice}
Each orbit of cut pairs \(L\le U\) is closed under coordinatewise minimum and maximum.
\end{lemma}
\begin{proof}
Each new coordinate has its previous kind and relations to the names. Equality of the two coordinates is preserved. For paired coordinates the smaller or larger support point supplies both new coordinates. In the remaining case \(L<U\) with room for an intermediate cut. To take a maximum choose the pair \(j\) with larger left coordinate. Then
\[
                 \max(L_1,L_2)=L_j<C<U_j\le\max(U_1,U_2)
\]
for some cut \(C\). For a minimum choose the pair with smaller right coordinate. Thus strict nonadjacency is preserved, and Lemma~\ref{lem:orbits} applies.
\end{proof}

Each coordinate projection of an orbit is a full one-coordinate orbit, since projection commutes with the group action. Consequently lower bounds on the two coordinates of a target pair can be checked separately and merged by maximum. Upper bounds merge by minimum.

\subsection{A greatest fixed point}

For fixed finite parameters enumerate the set \(\Orbs\) of free profile orbits satisfying the allowed labels, \(0<a<1\), \(L_i\le U_i\), and all applicable one-point conditions of Lemma~\ref{lem:rect}, including the exclusions of empty sides. These tests are invariant within each orbit.

For \(O\in\Orbs\) of colour \(t_O\) and \(e\in\Ob(t_O)\), compute a bit \(b_e(O)\) using the protected target tests of Section~\ref{sec:parameters}. Their truth is constant on \(O\), since the thresholds and attainment bits are named. Write \(O\xrightarrow{e}O'\) if the colour of \(O'\) is allowed and some joint orbit satisfies the corresponding test of Section~\ref{sec:tests}. The latter check uses \(Q\) in the appropriate direction or \ref{ic:ff}, hence only labels and the joint order data.

Define a monotone map on subsets of \(\Orbs\) by
\begin{equation}\label{eq:fp}
 \Phi(Z)=\{O\in\Orbs:\ \forall e\in\Ob(t_O)\
       (b_e(O)\ \lor\ \exists O'\in Z\ (O\xrightarrow{e}O'))\}.
\end{equation}
Starting with \(Z_0=\Orbs\), iterate \(Z_{j+1}=\Phi(Z_j)\). Since \(\Phi(Z_0)\subseteq Z_0\), monotonicity shows that the sets decrease and stabilize after at most \(|\Orbs|\) strict decreases. Write \(Z_*\) for the result.

\begin{lemma}\label{lem:pruning}
For data extracted from a model, every orbit represented by a free point of that model belongs to \(Z_*\). Conversely, once the protected points realize the parameters and satisfy the protected label, shape, separation and chain conditions, one may take all profiles in all orbits of \(Z_*\) simultaneously. They satisfy every free-source request.
\end{lemma}
\begin{proof}
Let \(Y\) consist of the represented orbits. For each choose a representative from the model. Each actual witness either verifies a bit \(b_e\) or gives a joint orbit with another member of \(Y\). Thus \(Y\subseteq\Phi(Y)\). Induction gives \(Y\subseteq Z_j\) for every \(j\).

For the converse, the separation tests secure \ref{g:forced} for all pairs in the enlarged set. Every requirement of \ref{g:chain} concerns protected points. For any given free profile the fixed point supplies a protected witness by~\eqref{eq:freeup} and its variants, or a free target by moving a realizing joint orbit to the given source. Lemma~\ref{lem:tests} implements these choices on all copies. All free profiles can coexist because their colours have neither uniqueness nor chain requirements and are incident to no entanglement. This construction may produce an uncountable order. The witness closure in Lemma~\ref{lem:dense} yields a countable submodel whenever one is desired.
\end{proof}

For example, with no protected points and one unrestricted colour requiring a higher point of that colour, take \(\uu_x=\vbelow_x=\{t_x\}\). The open real interval \((0,1)\) supplies an orbit supporting its own upward request. For each coordinate \(a\) one can choose a larger coordinate in that orbit. This is the reason for starting the iteration with all candidates.

\subsection{Requests from protected points to free points}\label{sec:pf}

For \(s\in S_j\) and an allowed \(O\in Z_*\), an upward witness \(y\in O\) must pass \(P(s,y)\) and
\begin{equation}\label{eq:pf}
 a(y)>a(s),\quad L_i(y)\ge L_i(s),\quad U_i(y)\ge U_i(s)\ (1\le i\le k),
 \quad L_j(y)\ge s^+ .
\end{equation}
Apply~\eqref{eq:threshold} to the coordinate projections, using Lemma~\ref{lem:orbits} for the endpoints and attainment. On a common axis combine solutions by Lemma~\ref{lem:lattice}, and on different axes choose independently. Downward witnesses use \(P(y,s)\), upper bounds and \(U_j(y)\le s^-\).

For an incomparable witness the bounds have opposite directions. Enumerate the joint descriptions of
\[
                       (s^-,s^+,L_j(y),U_j(y))
\]
that project to the given support pair and the target orbit and satisfy \ref{ic:fp}. The orbit of \((s^-,s^+)\) is determined by its comparisons with the names, since its kinds and pairing are known. Lemma~\ref{lem:orbits} moves a realizing pair to these exact cuts. All other target axes are unrestricted within \(O\).

\begin{example}[One free orbit over a chain]
Return to Example~\ref{ex:layers}. Let \(S\) be a chain and require each \(S\)-point to have an incomparable \(f\)-point and each \(f\)-point to have an incomparable \(S\)-point and a higher \(f\)-point. Leave all other pairs unrestricted. In the displayed model both colours occur above and below every point. Choose an embedding of the linear extension with \(a[S]\) coinitial and cofinal in \((0,1)\), for instance by embedding the layers indexed by \([n,n+1)\cap\QQ\) in \((d_n,d_{n+1})\), where \(d_n=2^n/(1+2^n)\) for \(n\in\ZZ\). The only named real values are the endpoints, and the only named cuts are empty and full.

Consider the free orbit with this label, arbitrary \(a\in(0,1)\) and cuts \((s^-,s^+)\) at an arbitrary \(s\in S\). Its incomparable request is met at \(s\). Increasing \(a\) while keeping both cuts gives a target in the same orbit for its upward request. Hence the orbit survives~\eqref{eq:fp}. Conversely each \(s\) finds a free target by selecting precisely its own pair of cuts. This illustrates how the real coordinate can vary independently of the support of the cuts.
\end{example}

In general, a protected point needs only its label and the comparisons of its coordinates with the names to decide whether some surviving free target works. We require each declared free colour to occur in \(Z_*\) and each listed protected label to be realized on the tree.

\begin{proposition}\label{prop:orbitcost}
The finite parameter choices have polynomial-length descriptions in \(q\). On each choice, the orbit table, all free edges and \(Z_*\) can be computed in \(2^{q^{O(1)}}\) deterministic time. The same bound applies to testing a protected source against the resulting table.
\end{proposition}
\begin{proof}
The polynomial bound on names and protected labels was obtained in Section~\ref{sec:parameters}. A free label uses \(O(g+\log(g+1))\) bits. On each of \(k\) axes even a full order matrix on the names and the extra entries takes polynomially many bits. Enumerate these strings, testing consistency and projections as above. The numbers of orbits, pairs and joint descriptions are each singly exponential. Iteration of~\eqref{eq:fp} takes polynomial time in the explicit table size. A scan for one protected point uses at most the same exponential bound.
\end{proof}

\section{Encoding the protected points on a tree}\label{sec:tree}

Use the full binary tree \(\{0,1\}^*\) with inorder \(\prec\), visiting the left subtree before its root and the right subtree after it. Placing the root at \(1/2\) and recursively taking the midpoints of the two half intervals identifies this order with the dyadic rationals in \((0,1)\). Thus every countable linear order embeds into it. Select some nodes as protected points and label them by the listed protected labels. Other nodes carry auxiliary data only. When \(k=0\) we may leave every node unselected.

We describe a finite collection of tests. At a node \(v\) a query has the form
\begin{equation}\label{eq:query}
        \exists w\in J(v)\ \bigl(\eta(w)\land b(w)\mathrel{\triangleleft} c(v)\bigr),
        \qquad \triangleleft\ \in\{<,\le,>,\ge\},
\end{equation}
where \(J(v)\) is the whole tree, the strict inorder prefix or the strict inorder suffix of \(v\). The filter \(\eta\) uses unary data of \(w\), and \(b,c\) are single numerical registers or synchronized constants. We also use pure existence and the two extrema of a filtered register with their attainment bits. A filter may use Boolean answers from previous stages. Section~\ref{sec:summary} implements these queries simultaneously.

\subsection{Chains and numerical codes}

Require the register \(a\) to increase strictly in inorder on selected nodes. Give each point of \(S_i\) a rank \(r_i\in(0,1)\) increasing strictly in inorder on \(S_i\). These tests forbid a later candidate with a value at most the current one. Require every listed label to occur. For a singleton chain forbid an earlier point of that chain at each of its points. For a dense chain require at each of its points \(s\) both an earlier and a later chain point and require
\begin{equation}\label{eq:density}
       \inf\{a(t):t\in S_i,\ s\prec t\}
       \quad\text{to be unattained in this set.}
\end{equation}
By strict increase, attainment is equivalent to a least later point. This proves that the test is exactly density together with the stated endpoint conditions.

Represent each of \(L_i(v),U_i(v)\) by a real number \(p\in[0,1]\) and a bit \(\epsilon\), interpreted as
\begin{equation}\label{eq:code}
 C_i(p,\epsilon)=\{s\in S_i:r_i(s)<p\ \lor\ (r_i(s)=p\land\epsilon=1)\}.
\end{equation}
For \(s\in S_i\) require its own two codes to be \((r_i(s),0)\) and \((r_i(s),1)\). Code order is lexicographic with \(0<1\). A weak inequality of codes implies inclusion of their cuts. To test \((p,\epsilon)\le_{\rm lex}(p',\epsilon')\) use \(p<p'\) for \((\epsilon,\epsilon')=(1,0)\), and \(p\le p'\) otherwise. If a bit is remote, split the filter by that bit.

Use weak code comparisons for \(L_i(v)\le U_i(v)\) and for \(M,W\) between protected points. In the extraction direction these tests are exact for a canonical choice of ranks. Identify a dense chain with \(\QQ\cap(0,1)\), use the rational support with its opening or closing bit for each principal boundary, and use the irrational boundary with bit zero elsewhere. The empty and full cuts use \(0,1\). On a singleton use its two own codes for the two possible cuts. Thus equal cuts receive equal codes and all inclusions are preserved. For arbitrary ranks, distinct codes can denote the same cut. In tests of strict inclusion, equality or extrema of actual cuts we use membership in~\eqref{eq:code} as follows.

\subsection{Names, order and extrema}

Represent a named cut \(C\) on \(S_i\) by a membership bit on that chain. Forbid an earlier nonmember at every member. The following checks verify the guessed finite description.
\begin{itemize}
\item Check \(C\subseteq D\) by absence of a point in \(C\setminus D\). Testing both directions determines equality and strict order. Test emptiness and fullness by existence in \(C\) and its complement.
\item A greatest member is a member with no later member. A least point of the complement is a nonmember with no earlier nonmember in the chain. These two searches determine the kind of a proper nonempty cut on a dense chain.
\item For \(C<D\) the cuts are paired exactly if \(D\setminus C\) is nonempty and has no two points. The latter test forbids any earlier point of the difference at a point of the difference. On the singleton chain verify the two possible cuts directly.
\end{itemize}
For a variable code giving \(C_v\) and a named cut \(C\), test nonemptiness of each of
\begin{equation}\label{eq:diff}
                         C\setminus C_v,\qquad C_v\setminus C .
\end{equation}
Each uses one named bit at the candidate and one comparison with its rank. Thus every local cut can be compared exactly with all names.

For a label \(\sigma\) and coordinate \(C_v\) on axis \(i\), verify the proposed supremum \(B^+\) and infimum \(B^-\) by checking at every \(t\in S_i\)
\begin{align*}
 t\in B^+ &\iff \exists v\in S_\sigma\ (t\in C_v),\\
 t\in B^- &\iff \neg\exists v\in S_\sigma\ (t\notin C_v).
\end{align*}
The right sides compare a candidate code value with \(r_i(t)\), splitting by the candidate's bit. These equations verify union and intersection. Using~\eqref{eq:diff} mark the points where \(C_v=B^\pm\) and search for this mark within \(S_\sigma\) to verify attainment.

Represent every real name by a register equal across parent-child edges. Choose common bounds denoted \(0,1\) in increasing order. An increasing affine rescaling of the bounded interval gives the indicated values. Check the order of the real names and compare the proposed extrema of \(a\) on each label with the whole-tree filtered extrema and attainment bits. All protected one-point tests of Lemma~\ref{lem:rect} use only local data and comparisons with verified names.

\subsection{Universal and existential tests between protected points}

For \ref{g:chain}, fix a current label and a candidate label on the same or an entangled chain. In the strict suffix forbid any candidate violating \(P\) and, separately, any violation of any individual comparison in \(M,W\). Each such test uses at most one comparison of registers by the code rule. The order of \(a\) already agrees with inorder. In particular, all the cut codes are nondecreasing in lexicographic order along each single chain.

For an upward request from a protected point \(x\), choose a protected target label \(\sigma\) on \(S_j\). Require the candidates of that label strictly after \(x\) to form a nonempty set and check \(P\). For \(x\in S_i\), the additional bounds, besides coordinatewise monotonicity from \(x\) to the target \(y\), are
\[
                        x^+\le L_i(y),\qquad U_j(x)\le y^- .
\]
Test each lower bound separately in code order on the same candidate set. The split into two remote bit values is internal to each query. The full codes are nondecreasing on that set, so Lemma~\ref{lem:combine} supplies a common witness. For a downward request take earlier candidates, reverse the comparison and use upper bounds. For incomparability with a target on \(S_j\), apply \ref{ic:pp} by looking for a later member of \(U_j(x)\) or an earlier nonmember of \(L_j(x)\) on \(S_j\). Each search uses one rank comparison. The strict scopes ensure distinctness.

Finally allow a free target by the test of Section~\ref{sec:pf}. Take the disjunction over all eligible target alternatives for each request separately. The free table can be scanned when evaluating a local transition using the verified comparisons with names as input.

\begin{proposition}\label{prop:tree}
For fixed finite choices passing the free-colour occurrence test, the protected structure required by Proposition~\ref{prop:reconstruct} with the surviving free orbits exists exactly when the tree tests above have a solution. There are polynomially many filtered register queries in \(q\).
\end{proposition}
\begin{proof}
For extraction, embed the protected points in inorder in their \(a\)-order, use canonical ranks and codes, and mark the actual named cuts. Every actual free witness belongs to a surviving orbit by Lemma~\ref{lem:pruning}. Conversely decode the selected nodes and their cuts by~\eqref{eq:code}. The shape tests and the verifications of the names give precisely the axes and parameters used in the orbit calculation. Weak code comparisons imply cut inclusion, so the protected comparisons and the combined witnesses pass the semantic tests. Lemma~\ref{lem:pruning} now applies.

For the count, the lists of protected labels, axes, coordinates, names and requests all have polynomial size. The filters above use a bounded number of these indices, one code bit, membership in at most two names, or the answer to a previously specified test such as equality to a named extremum. The number of stages of such tests is fixed. The scan of the free table uses the same local data for each orbit. Hence it contributes computation time per transition and uses no per-orbit tree registers.
\end{proof}

\section{From inorder queries to subtree extrema}\label{sec:summary}

We give the details of the numerical tree test, including its dependence on the number of registers. Use real registers and discrete bits at every node, with local tests on a node and its two children. A branch condition requires a designated event infinitely often on every infinite branch. We shall have a finite conjunction of such B\"uchi conditions. All numerical tests use order and equality only.

For a filter \(\eta\) and a numerical register \(b\), choose synchronized sentinels \(\bot<0<1<\top\) and form two registers
\[
 b^+(v)=\begin{cases} b(v)&\eta(v),\\ \bot&\text{otherwise},\end{cases}
 \qquad
 b^-(v)=\begin{cases} b(v)&\eta(v),\\ \top&\text{otherwise}.\end{cases}
\]
All relevant unmasked values are in \([0,1]\). The supremum of \(b^+\) and infimum of \(b^-\) in a subtree including its root give the filtered extrema, with the sentinels detecting emptiness. Use a fixed interior value for pure existence. A \emph{summary} records emptiness, both extrema and their attainment by actual candidates. For a finite union of sets, take the maximum of the suprema and the minimum of the infima. An extremum is attained if some nonempty part with this extremum attains it. Write \(\sqcup\) for this operation and use the empty summary as identity.

\subsection{Attainment}

For now assume the true subtree extrema are available. Let \(u_v\) be a filtered subtree supremum at \(v\) and \(A_v\) its proposed attainment bit. Require
\begin{equation}\label{eq:attain}
 A_v\ \Longleftrightarrow\
 (\eta(v)\land b(v)=u_v)\ \lor\
 \bigvee_{w\in\{v0,v1\}} (u_w=u_v\land A_w).
\end{equation}
For each true bit choose one successful disjunct, stopping at the current node or pointing to the specified child. For each such system of pointers impose the B\"uchi condition that the branch traverses infinitely many edges which do not follow its pointer. A node with no pointer breaks the chain on either outgoing edge.

\begin{lemma}\label{lem:attain}
These conditions characterize the correct attainment bits. The construction also applies to infima.
\end{lemma}
\begin{proof}
Starting at a true bit and following pointers forever would yield an infinite branch whose tail follows the pointers at every step. Thus the walk stops at a candidate attaining the original value. Conversely, if a candidate attains the supremum then each subtree on the finite path to it has that same supremum. Equation~\eqref{eq:attain} propagates truth up the path. For correct bits choose a nearest attaining descendant at each true node. The distance to a nearest such descendant strictly decreases when a pointer is followed, so the branch condition holds. Reverse the order for infima.
\end{proof}

\subsection{Inorder scopes}

Write \(S(v)\) for the subtree summary and \(N(v)\) for the summary of \(v\) alone. Let \(B(v),D(v)\) be the summaries strictly before and strictly after the entire subtree of \(v\). Both are empty at the root. The inorder decomposition gives
\begin{equation}\label{eq:inorder}
\begin{array}{ll}
 B(v0)=B(v),& B(v1)=B(v)\sqcup S(v0)\sqcup N(v),\\
 D(v1)=D(v),& D(v0)=D(v)\sqcup N(v)\sqcup S(v1).
\end{array}
\end{equation}
These equations determine the outside summaries by induction on depth. The strict prefix, strict suffix and whole-tree summaries at \(v\) are, respectively,
\[
 B(v)\sqcup S(v0),\qquad S(v1)\sqcup D(v),\qquad
 B(v)\sqcup S(v)\sqcup D(v).
\]
Apply~\eqref{eq:threshold} after testing nonemptiness. This answers~\eqref{eq:query} and supplies the attainment information for~\eqref{eq:density}. For staged filters the argument proceeds in their order of definition. Finite summary equations can all be enforced by order comparisons and Boolean tests in each local window.

\section{An exponential-time tree test}\label{sec:cost}

We specialize the path certificates of Toru\'nczyk and Zeume \cite[Sections~4.1 and~4.3]{TZ} to extrema over entire subtrees. We include the realization argument because the size estimate depends on the form of the branch conditions and on exactly which values must be stored.

\subsection{Local equations and finite paths}

For each required supremum of a masked register \(b\), use a register \(u_b\) with
\begin{equation}\label{eq:rec}
                   u_b(v)=\max\{b(v),u_b(v0),u_b(v1)\}.
\end{equation}
For an infimum use a register \(l_b\) and the minimum equation. A \emph{pre-run} satisfies these equations, the preceding local tests and the branch conditions. Iterating~\eqref{eq:rec} shows that \(u_b(v)\) bounds all \(b\)-values in its subtree. To make the bound least, we will arrange for descendants to approach it.

Fix a cyclic list of all requested extrema, counting the two directions separately. Partition the nodes into finite downward paths of consecutive nodes, allowing paths of one node. The root path has the first entry. Every other path carries the successor of the entry on the path containing the parent of its first node. When the list is empty this entire certificate is omitted.

For a path from \(v\) to \(w\), put \(c=b(w)\) for its designated register. Its \emph{blocking values} are the values of all pre-run registers at \(v\) and its parent, using only \(v\) at the root. They include the extrema declarations and the synchronized constants. Require
\begin{equation}\label{eq:gap}
\begin{array}{ll}
 d=u_b(v): & [c,d)\ \text{contains no blocking value},\\
 d=l_b(v): & (d,c]\ \text{contains no blocking value}.
\end{array}
\end{equation}
Here the two rows correspond to the two possible directions of the path. Equation~\eqref{eq:rec} gives \(c\le d\) in the first row and its dual gives \(d\le c\) in the second.

\begin{lemma}\label{lem:cert}
A tree with true subtree extrema admits such a path certificate. Every pre-run with such a certificate can be realized with true subtree extrema, the same discrete data and the same order and equality relations in each pre-run window.
\end{lemma}
\begin{proof}
For necessity take a shallowest uncovered node \(v\). Its parent, if present, is covered and determines the next entry. The entire subtree at \(v\) is uncovered, since previously chosen paths began at depth at most that of \(v\) and a path reaching below \(v\) would have covered \(v\). In the supremum case choose a descendant \(w\), possibly \(v\), whose value exceeds the largest blocking value strictly below \(d\). Such a descendant exists by the supremum property. If there is no smaller blocking value any descendant works. This gives~\eqref{eq:gap}. Use the dual choice for infima. Cover the path from \(v\) to \(w\) and continue. Each level is finite, so every node is eventually covered.

For sufficiency process path starts by increasing depth. At a start \(v\) of depth \(n\), let \(c,d\) now be the current endpoint value and declaration. Apply to all pre-run registers in the entire subtree of \(v\) one increasing bijection \(f:\RR\to\RR\) fixing all the blocking values and satisfying
\begin{equation}\label{eq:approach}
                              |f(c)-d|<2^{-n}.
\end{equation}
If \(c=d\), use the identity. If \(c<d\), condition~\eqref{eq:gap} places no fixed point in \([c,d)\), and \(d\) itself is fixed. Send \(c\) to a point between \(c\) and \(d\) within the indicated distance of \(d\). Extend by linear interpolation between successive prescribed points and by translations on the two unbounded intervals. The case \(d<c\) uses the other row of~\eqref{eq:gap}.

Every internal window changes by a common increasing bijection. The only window crossing the boundary has parent above \(v\) and sees the unchanged values at \(v\). Hence all its comparisons, including comparisons with the other child, are preserved. For a later path inside the subtree, its start, its parent and its endpoint have all been transformed together. Paths disjoint from the subtree retain their gap tests as well. Thus all the remaining transformations are possible.

Once a path has been treated, a later subtree cannot contain its endpoint. A root of such a subtree would be an ancestor of that endpoint at least as deep as the earlier start, hence a node of the earlier path. Distinct paths are disjoint. This also fixes the treated start thereafter. Each node has only finitely many ancestors, so every register eventually stabilizes. The stable assignment preserves every local window order, and~\eqref{eq:approach} holds for every treated path with its stable endpoint and declaration.

Fix a node \(v\) and write \(d=u_b(v)\) in this assignment. If some descendant attains \(d\) we are done. Otherwise~\eqref{eq:rec} supplies a child with the same declaration, and repetition gives an infinite branch with constant declaration \(d\) below \(v\). Each certificate path is finite. Each time the branch enters a new path its entry advances cyclically. There are therefore arbitrarily deep starts \(v_j\) below \(v\) designated for this supremum. Their endpoints \(w_j\) lie in the subtree of \(v\), even when they leave the branch, and satisfy
\[
                    d-2^{-\operatorname{depth}(v_j)}< b(w_j)\le d.
\]
Thus the true supremum is \(d\). The reverse inequalities give every infimum. All discrete branch conditions have been preserved, so Lemma~\ref{lem:attain} and~\eqref{eq:inorder} now give the correct answers to every query.
\end{proof}

\subsection{Finite states}

Mark path starts, including the root. At each node at most one child may be a continuation, that is, a nonstart. Require infinitely many starts on every branch, making each path finite. Check the cyclic entries locally. One extra register carries the endpoint value \(c\) unchanged along the path and equals the appropriate \(b\)-value at its last node. At the start test~\eqref{eq:gap} against the pre-run registers, checking the parent's part in the parent window. The extra register is used solely to check the certificate and is excluded from the blocking values.

All events on edges can be recorded at the child in a bit checked by the parent. For the finitely many B\"uchi requirements use a counter waiting for the next event in a fixed cyclic order. Signal acceptance when the counter completes a round. An infinite branch completes infinitely many rounds exactly when each event occurs infinitely often. An empty list has an always accepting condition.

\begin{lemma}\label{lem:finite}
Suppose the local description uses \(h\) registers and \(p\) discrete bits per node, including the certificate and acceptance counter. It can be tested by a finite nondeterministic B\"uchi tree automaton with at most \(2^{O(p+h\log(h+2))}\) candidate state triples and joint register orders to examine in total.
\end{lemma}
\begin{proof}
A state records the discrete bits and the total preorder of the \(h\) register positions. For a parent and its two children guess the total preorder on all \(3h\) positions, checking the three restrictions, the local tests and the discrete update. Use the prescribed root tests for initial states.

Actual values yield these orders. Conversely assign real values to the root classes in increasing order. Given the parent values and a successful joint order for the transition, reuse the parent values for tied classes. Insert each finite list of new intermediate classes in the appropriate open interval and place the outer classes on the two unbounded sides. This assigns both children simultaneously. Only a child's own values are needed again when processing its children. Induction on depth realizes the whole tree, preserving the branch bits. The joint preorder is described by at most \((3h)^{3h}\) rank vectors when \(h>0\), and the discrete choices use at most \(2^{3p}\) strings. For \(h=0\) there is a unique empty order.
\end{proof}

For completeness, emptiness takes polynomial time in the explicit state and transition lists. Let \(K\) be the set of states, \(A\) the accepting states, and \(\operatorname{Pre}(X)\) the states with a transition having both children in \(X\). Compute
\begin{equation}\label{eq:buchi}
 \nu X\,\mu Y\,\bigl((A\cap\operatorname{Pre}(X))\cup\operatorname{Pre}(Y)\bigr),
\end{equation}
where \(\nu\) starts at \(K\) and \(\mu\) at \(\varnothing\). At the outer fixed point the first stage of entry to the inner iteration gives a rank. Follow transitions decreasing that rank until an accepting state can send both children back into the outer set. Repeat to obtain an accepting tree. Conversely let \(X\) consist of states admitting an accepting tree. In such a tree every branch reaches a first accepting node whose children are in \(X\). The first visits have bounded depth, since otherwise the finitely branching tree of prefixes avoiding acceptance would have an infinite branch by K\"onig's lemma. Induction on the bound places the root in the inner fixed point for this \(X\). Thus \(X\) is contained in the greatest fixed point. Acceptance requires an initial state in~\eqref{eq:buchi}. Each iteration changes a subset at most \(|K|\) times before stabilizing.

\subsection{Putting the bounds together}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
First choose the occurring colours and a compression branch by Proposition~\ref{prop:compress}. For its instance of length \(q=m^{O(1)}\), choose the protected shapes and label lists, separators, extrema, attainment bits and orders of names. Compute the surviving orbits by~\eqref{eq:fp}, check free occurrences, and run the tree test.

Given a model, the pruned quotient and Lemma~\ref{lem:dense} give a countable model of a chosen branch. Its actual data supply all parameters and surviving orbits by Lemmas~\ref{lem:rect} and~\ref{lem:pruning}. The canonical tree encoding and Lemma~\ref{lem:cert} yield an accepting run. Conversely an accepting run gives a pre-run by Lemma~\ref{lem:finite} and a realization with true extrema by Lemma~\ref{lem:cert}. Decode the protected chains by Proposition~\ref{prop:tree}. Add the surviving free profiles, reconstruct the order by Proposition~\ref{prop:reconstruct} and substitute the block templates. The result satisfies the input.

Each branch is described by polynomially many bits in \(m\). Proposition~\ref{prop:orbitcost} gives singly exponential work per orbit table. By Proposition~\ref{prop:tree}, the summaries, attainment pointers, code values and membership bits use polynomially many registers and bits. The path certificate adds one register, path flags and a cyclic index. The branch conditions are polynomial in number. Hence \(p,h=q^{O(1)}\) in Lemma~\ref{lem:finite}. For each candidate window, the polynomially many local tests and the scans of the free table take \(2^{q^{O(1)}}\) time in total. Enumerating all windows and solving~\eqref{eq:buchi} therefore take \(2^{q^{O(1)}}\) time. The objects enumerated here are finite bit strings, rank vectors and tables. Their tests use only discrete comparisons, set operations and table scans, with polynomial overhead in the explicit lengths. Multiplying by the number of branches gives \(2^{m^{O(1)}}\) deterministic time.
\end{proof}

By Proposition~\ref{prop:scott} a sentence of length \(n\) yields branches of length \(m\le 2^{n^{O(1)}}\), with at most doubly exponentially many branches. For each branch the last bound is
\[
                  2^{m^{O(1)}}\ \le\ 2^{\,2^{n^{O(1)}}}.
\]
The product with the branch count is still doubly exponential. This proves the upper bound of Theorem~\ref{thm:main}.

\section{The monadic lower bound}\label{sec:hard}

Kiero\'nski \cite{K03,K06} proved \dexp-hardness of general satisfiability for an equality-free two-variable guarded fragment with a single transitive guard \(T\) and unary ordinary predicates. Binary occurrences of \(T\) serve as guards. We give a uniform translation that keeps the unary signature apart from one extra predicate \(J\).

\begin{lemma}\label{lem:guard}
Replace each transitive guard \(T(u,v)\) by
\begin{equation}\label{eq:guard}
                    \theta(u,v)=(u<v)\lor(u=v\land J(u)).
\end{equation}
A source sentence \(\varphi\) has a transitive model exactly when the translated sentence \(\varphi^\theta\) has a strict partial order model.
\end{lemma}
\begin{proof}
Given a target model, interpret \(T\) by~\eqref{eq:guard}. Two strict steps compose by transitivity of the order, and a diagonal step leaves the other step unchanged. Thus \(T\) is transitive, and the interpretation gives the source sentence by substitution.

Conversely, given a transitive model \(\mathcal M\) with domain \(M\), take \(M\times\ZZ\) and define
\[
         (u,k)<(v,l)\quad\Longleftrightarrow\quad
                 T^{\mathcal M}(u,v)\land k<l .
\]
The product is transitive and irreflexive. Pull unary predicates back by the projection \(\pi(u,k)=u\) and set \(J(u,k)\) precisely when \(T^{\mathcal M}(u,u)\).

Induct on guarded formulas, treating a quantifier and its guard as a single formation step. For an assignment \(s\) on the product we show
\[
             \mathcal N,s\models\xi^\theta
             \quad\Longleftrightarrow\quad
             \mathcal M,\pi\circ s\models\xi ,
\]
where \(\mathcal N\) is the product structure. Unary atoms and Booleans follow immediately. Each target guard edge projects to a source edge. For the converse, given \(T(u,v)\) and a fixed copy \((u,k)\), take \((v,k+1)\). With \((v,k)\) fixed, take \((u,k-1)\). When both variables are bound together take \((u,0),(v,1)\). A repeated-variable guard is represented exactly by \(J\). Quantification with a unary guard uses surjectivity of \(\pi\). These lifts and projections transfer existential witnesses in both directions by induction on the guarded body. Universal quantification follows by negation. The source uses only unary ordinary atoms and has no equality, so distinct lifts of one source element agree on every ordinary atomic test.
\end{proof}

For instance a two-way pair \(T(u,v),T(v,u)\) can be followed in the strict order as
\[
                 (u,0)<(v,1)<(u,2)<(v,3)<\cdots .
\]
Negative levels give the corresponding predecessors. The translation has constant overhead per guard in formula syntax and is polynomial-time on indexed binary encodings.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:guard} transfers the guarded lower bound to the monadic case, which is included in the full language. The upper bound proved in Section~\ref{sec:cost} applies to both.
\end{proof}

\section{Formalization in Lean}\label{sec:lean}

The Lean~4 development \texttt{FO2PO} uses a finite list of relation arities, two variable names, and a separate strict order symbol. It defines satisfaction on nonempty domains. The development includes Boolean decision procedures, their correctness proofs and polynomial-time reductions for the lower bound. The time upper bounds in Theorems~\ref{thm:main} and~\ref{thm:explicit} are proved above. Their Lean verification is in progress.

The explicit encoding uses a unary count of colours and binary indices in lists of clauses and targets. The table in Section~\ref{sec:normal} follows the ordering of the arguments in \cite{MT}. In the Lean syntax \texttt{b4} takes the forbidden direction as its arguments. Thus B4 for \((\alpha,\beta)\) in the table is encoded as \(\mathtt{b4}\ \beta\ \alpha\), excluding a \(\beta\)-point below an \(\alpha\)-point.

The following declarations belong to the \texttt{FO2PO} namespace.
\begin{itemize}
\item \texttt{decidability} gives solvers for sentences and explicit normal forms.
\item \texttt{ProtectedBranchExtraction.input\_correct} identifies acceptance by the concrete sentence test with semantic satisfiability.
\item \texttt{tests\_correct} proves correctness on binary words for the general, monadic and explicit inputs. The encoded languages require well-formed inputs.
\item \texttt{hardness} gives polynomial-time many-one reductions from every language in \dexp{} to both sentence languages.
\end{itemize}

The formal development implements the two block templates of Section~\ref{sec:blocks}. It also proves realization of the extrema certificates and correctness of the finite tree test. For hardness it constructs the guarded source formulas from bounded computations and proves polynomial-time generation of their encodings. The mathematical argument in Section~\ref{sec:hard} invokes the published guarded lower bound for this step.

The Lean source is available at \url{https://github.com/ming65313/FO2PO-Lean}. The development builds with Lean~4.36.0 and its bundled standard library. The commands \mbox{\texttt{lake build}} and \mbox{\texttt{lake env lean Verify.lean}} build the library and check the four declarations. Their axiom dependencies are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Use of artificial intelligence.}
The author used OpenAI's ChatGPT and Codex in developing the mathematical arguments, working with the Lean formalization, and drafting and revising the manuscript.


\begin{thebibliography}{9}
\setlength{\itemsep}{4pt}
\bibitem{K03}
E.~Kiero\'nski.
The two-variable guarded fragment with transitive guards is 2EXPTIME-hard.
In \emph{Foundations of Software Science and Computation Structures},
LNCS 2620, pp.~299--312, Springer, 2003.
\doi{10.1007/3-540-36576-1_19}.

\bibitem{K06}
E.~Kiero\'nski.
On the complexity of the two-variable guarded fragment with transitive guards.
\emph{Information and Computation} 204(11), 1663--1703, 2006.
\doi{10.1016/j.ic.2006.08.001}.

\bibitem{KT}
E.~Kiero\'nski and L.~Tendera.
Finite satisfiability of the two-variable guarded fragment with transitive guards and related variants.
\href{https://arxiv.org/abs/1611.03267v3}{arXiv:1611.03267v3}, 2018.

\bibitem{MT}
D.~Marzec and L.~Tendera.
On two-variable first-order logic with a partial order.
\emph{Journal of Logic and Computation} 36(2), exaf068, 2026.
\doi{10.1093/logcom/exaf068}.

\bibitem{PH}
I.~Pratt-Hartmann.
Finite satisfiability for two-variable, first-order logic with one transitive relation is decidable.
\emph{Mathematical Logic Quarterly} 64, 218--248, 2018.
\doi{10.1002/malq.201700055}.
Preprint \href{https://arxiv.org/abs/1707.05558}{arXiv:1707.05558}.

\bibitem{ST}
W.~Szwast and L.~Tendera.
On the satisfiability problem for fragments of the two-variable logic with one transitive relation.
\emph{Journal of Logic and Computation} 29(6), 881--911, 2019.
\doi{10.1093/logcom/exz012}.

\bibitem{TZ}
S.~Toru\'nczyk and T.~Zeume.
Register automata with extrema constraints, and an application to two-variable logic.
\emph{Logical Methods in Computer Science} 18(1), 42:1--42:38, 2022.
\doi{10.46298/LMCS-18(1:42)2022}.
\end{thebibliography}
\end{document}